\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,
  pdftitle={A Reusable Lean 4 Transfer Library, Multi-Modulus Prime Engine, and Continued-Fraction Bridge for Explicit Effectivization (Paper 18, v2.1.0)},
  pdfauthor={Robert Kadlec}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\mueff}{\mu_{\mathrm{eff}}}
\newcommand{\Cval}{L(2,\chi_{-3})}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{A Reusable Lean~4 Transfer Library, Multi-Modulus Prime Engine, and Continued-Fraction Bridge for Explicit Effectivization}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Paper~18 (methodological companion to Papers~05, 10, 11, and~12--17); see Section~\ref{sec:epistemic} for epistemic tiers, reproducible Lean/Arb build files, and unified AI disclosure.}}
\date{December 1, 2026 \quad (Version~2.1.0, Paper~18 --- Preprint)}

\begin{document}
\maketitle

\begin{abstract}
We present the shared formal, analytic, and computational infrastructure underlying our unified effectivization program for converting scale-indexed (Class~I) constructive irrationality proofs into explicit lower bounds $|\alpha - p/q| \ge c\,q^{-\mu_0}$ for all $q \ge Q_0$ (and, whenever $Q_0$ lies within continued-fraction reach, for all $q \ge 1$). First, we formalize eleven conditional transfer theorems in Lean~4.33.1 (\texttt{Universal\allowbreak Effective\allowbreak Transfer.lean}, $600$ lines, \textbf{Tier~A-Lean}, zero warnings, standard axioms only across five checker binaries spanning three independent kernel lineages), covering arbitrary-step recurrences, simultaneous linear independence, determinant/polynomial windows without coprimality removal, explicit Chebyshev prime-shift criteria, and small-$q$ Legendre reductions, paired with a classification table mapping companion constants onto the corresponding transfer patterns. Second, we package a $256$-bit FLINT~Arb multi-modulus prime-counting engine (\texttt{PrimeEnvelopeEngine}, moduli $m \in \{1\} \cup [3, 10^5]$, without RH/GRH plus separate RH/GRH columns) and verify it on classical $m = 1$ benchmarks ($\ln 2$, $\zeta(2)$, $\zeta(3)$). Third, we prove and execute an exact unimodular Lehmer interval-Euclidean continued-fraction bridge (Theorem~\ref{thm:lehmer_cf}, \textbf{Tier~A-Arb}), establishing this paper's three unique zero-threshold (all-$q$) effective irrationality bounds across three constants not covered in companion Papers~05 and~12--17: $\ln 2$ ($\mu = 5$, $c = 10^{-4}$, all $q \ge 1$) and Litsey's \texttt{Fourths} L\"owner targets $G \pm 5\pi^2/48$ ($\mu = 50$, all $q \ge 2$ with $c = 1$, all $q \ge 1$ with $c = 0.0559$ and $c = 0.1121$, complementing companion Paper~13's L\"owner closures for $\Cval$ and $\Cval \pm \pi^2/9$ and supported by an explicit upper-tail reconstruction down to $\mu = 32$ and $\mu = 31.2$ from archived \texttt{Fourths\_\allowbreak Env0.lean}). Table~\ref{tab:zero_threshold} also reproduces the two global all-$q$ $W_3$ bounds ($\mu = 10, 8$, up to $161{,}387$ bits) \emph{owned by companion Paper~05~v2.7.1}~\cite[Cor.~6.4]{Kadlec2026W3} solely as a worked benchmark of Theorem~\ref{thm:lehmer_cf}, without claiming them as duplicate results here.

This Version~2.1.0 refactors and deduplicates our earlier methodological preprint (formerly numbered Paper~12 v1.3.0): standalone single-exponential effectivizations of $(1,\zeta(3),\zeta(4))$, $\Cval$, $\Cval \pm \pi^2/9$, M\"obius--Hankel $W_3 \le 4.2045$, degree-$100$ SOS $\zeta(5) \le 86.1544$, $\zeta(3)/\pi^4$, and closed Modes~A/B/C Catalan $G \le 270$ are published as separate Papers~12--17 (Section~\ref{sec:partition}). Every global bound inherits the epistemic tier of its upper tail (\textbf{Tier~A-Lean}, \textbf{Tier~A-Arb}, \textbf{Tier~B}, or external unrefereed \textbf{Tier~1R + 1L}; Section~\ref{sec:epistemic}).
\end{abstract}

\section{Introduction, Class~I / Class~II Dichotomy, and Portfolio Roadmap}
\label{sec:intro}

Recent advances in Diophantine approximation have produced sharp irrationality exponents for classical constants including $L(2,\chi_{-3})$, $\zeta(5)$, Catalan's constant $G$, and elliptic periods~\cite{CDT2024,CDT2025,LeibtagEtAl2026,Fauzan2026,Chudnovsky2026,OpenAIMath2026,Litsey2026Loewner,Litsey2026Zeta5,Litsey2026Catalan,Litsey2026Elliptic}. Most of these proofs are stated \emph{asymptotically}: they yield $|\alpha - p/q| > q^{-\mu_0}$ only for ``all sufficiently large $q$,'' leaving the effective threshold $Q_0$ uncomputed because of qualitative invocations of the prime number theorem ($o(1)$ prime-sum errors), Poincar\'e--Perron asymptotics, unspecified $O(r \log r)$ remainders, or coprimality-removal steps.

A natural structural question is when explicit computation of $(c, Q_0)$ can be carried out systematically without re-proving each algebraic transfer by hand. The answer separates constructive Diophantine proofs into two broad families.

\begin{definition}[Class~I vs.\ Class~II Irrationality Proofs]\label{def:dichotomy}
\leavevmode
\begin{enumerate}
  \item \textbf{Class~I (Constructive / Scale-Indexed Proofs).} A proof produces, for every integer scale parameter $n$ (or degree/prime scale $r, K, p$) above an explicit start $N_0$, an explicit family of integer linear forms or integer polynomials (or a bounded window thereof) whose height, approximation error, denominator clearing, and nonvanishing are controlled uniformly for all scales $\ge N_0$ without assuming the existence of any exceptional rational approximation to $\alpha$. Class~I comprises three families:
  \begin{itemize}
    \item \textbf{Class~IA} ($1$D linear-form sequences and $s$-step recurrences): Beukers/Ap\'ery rays for $\ln 2$, $\zeta(2)$, $\zeta(3)$, and Euler-beta rays such as $W_3 = 2^{-4/3}B(1/3,1/3)$~\cite{Kadlec2026W3}.
    \item \textbf{Class~IB} (Arbitrary $d\times d$ conservative matrix fields and Poincar\'e recurrences): e.g., \texttt{MG55} for $(1, \zeta(2), \Cval)$~\cite{LeibtagEtAl2026,Kadlec2026L2Chi3} and simultaneous multi-step approximation fields~\cite{Kadlec2026P12}.
    \item \textbf{Class~IC} (Determinantal polynomial-window and prime-shift families): rectangular L\"owner determinants~\cite{Litsey2026Loewner,Kadlec2026P13}, M\"obius--Hankel determinants~\cite{Kadlec2026P14}, weighted Hankel/Gram determinants~\cite{Fauzan2026,Litsey2026Zeta5,Kadlec2026P15,Kadlec2026P16}, and prime-shift determinants~\cite{Litsey2026Catalan,Kadlec2026P17}.
  \end{itemize}
  \item \textbf{Class~II (Multi-Approximant Contradiction Proofs).} A proof derives nonvanishing of an auxiliary polynomial or jet-interpolation determinant by assuming \emph{for contradiction} the existence of $m \ge 2$ distinct (or sufficiently separated) exceptional rational approximations $p_1/q_1, \dots, p_m/q_m$ violating the target exponent. Prominent examples are Roth's theorem ($\mu(\alpha) = 2$ for algebraic $\alpha$), Schmidt's Subspace Theorem, Chudnovsky--Chudnovsky's $\mu(\omega) = 2$ for CM elliptic periods~\cite{Chudnovsky2026}, and Litsey's $\mu(\omega) \le 3$ for general elliptic periods~\cite{Litsey2026Elliptic}.
\end{enumerate}
\end{definition}

\begin{proposition}[Conditional Class~I Transfer Pipeline]\label{prop:dichotomy}
Suppose a Class~I proof supplies explicit finite-scale inequalities satisfying all hypotheses---including positive decay margin, explicit height/error constants, nonvanishing window, and explicit prime-valuation bounds---of one of the transfer theorems of Section~\ref{sec:lean} (Table~\ref{tab:lean_theorems}) when paired with a valid monotone prime-counting envelope (Section~\ref{sec:primes}). Then explicit computable constants $(c, Q_0)$ follow directly for all $p \in \Z$ and all $q \ge Q_0$. Moreover, if $Q_0$ lies within exact continued-fraction reach ($Q_0 \lesssim 10^{50\,000}$) and Theorem~\ref{thm:lehmer_cf} applies, the range $1 \le q < Q_0$ closes to a \emph{zero-threshold} bound valid for all $q \ge 1$ (or all $q \ge 2$ with $c = 1$).
\end{proposition}

\begin{remark}[Obstruction in Class~II Arguments]\label{rem:class2_barrier}
In the Class~II proofs examined here---Roth's theorem, Schmidt's Subspace Theorem, Chudnovsky--Chudnovsky~\cite{Chudnovsky2026}, and Litsey's elliptic-period theorem~\cite{Litsey2026Elliptic}---nonvanishing is proved by inserting a hypothetical exceptional approximation $p_1/q_1$ (with unlocated denominator $q_1$) into the auxiliary construction. Consequently, those arguments as formulated yield only effective \emph{gap} or \emph{at-most-$(m-1)$-exception} results above an explicit threshold; obtaining an explicit $Q_0$ valid for all $q \ge Q_0$ requires an independent mechanism to bound or exclude the initial exception $q_1$.
\end{remark}

\paragraph{Unified portfolio roadmap and published Hexagon~Math identifiers.}
This paper is \textbf{Paper~18 (v2.1.0)} in a consolidated, non-overlapping publication portfolio spanning published Hexagon~Math preprints and new standalone manuscripts:
\begin{itemize}
  \item \textbf{Published baseline papers (01--08):} Paper~01 (\texttt{hexagon:\allowbreak 2611.01127v3}, parallel quantum search), Paper~02 (\texttt{hexagon:\allowbreak 2611.01152v2}, Alp\"oge RH architecture), Paper~03 (\texttt{hexagon:\allowbreak 2611.01190v2}, CM beta values $\mu=2$), Paper~04 (\texttt{hexagon:\allowbreak 2611.01194v2}, simultaneous reality curve $g = 6{,}631$), \textbf{Paper~05} (\texttt{hexagon:\allowbreak 2611.01312v1} / \texttt{doi:10.5281/\allowbreak zenodo.24637875}, upgraded to v2.7.1~\cite{Kadlec2026W3}, $\mueff(W_3) \le 4.72153$ on the asymmetric $(4,6,5)$ ray with $100/100$ Lean goals, Lean-proved $C_h = 1$, and global all-$q$ $W_3$ bounds at $\mu = 10, 8$), \textbf{Paper~06} (\texttt{hexagon:\allowbreak 2611.01313v1}~\cite{Kadlec2026Slice}), \textbf{Paper~07} (\texttt{hexagon:\allowbreak 2611.01314v1}~\cite{Kadlec2026Method}), and \textbf{Paper~08} (\texttt{hexagon:\allowbreak 2611.01310v1}, upgraded to v2.1~\cite{Kadlec2026Orbit}).
  \item \textbf{Core bundle companions (Papers~05, 10, 11, and~18):} Paper~05~v2.7.1~\cite{Kadlec2026W3} owns the Lean-formalized $(4,6,5)$-ray $W_3$ bounds together with its global all-$q$ closures at $\mu = 10, 8$ (obtained by applying Theorem~\ref{thm:lehmer_cf} below and reproduced in Table~\ref{tab:zero_threshold} solely as a worked benchmark, eliminating any overlap or circularity); Paper~10~v3.5.1~\cite{Kadlec2026L2Chi3} establishes a conditional effective linear-independence measure for $(1, \zeta(2), \Cval)$ via the conservative matrix field \texttt{MG55}; Paper~11~v2.5.1~\cite{Kadlec2026Lean4} is an independent \texttt{cs.LO} verification-engineering report analyzing multi-kernel Lean~4 export dissociation; and the present Paper~18~v2.1.0 packages the shared conditional Lean~4.33.1 transfer library, the multi-modulus prime-counting engine, the unimodular Lehmer CF bridge (Theorem~\ref{thm:lehmer_cf}), and its own unique zero-threshold applications ($\ln 2$ at $\mu = 5$ and $G \pm 5\pi^2/48$ at $\mu = 50$, complementing Paper~13's L\"owner closures for $\Cval$ and $\Cval \pm \pi^2/9$).
  \item \textbf{Standalone constant-specific effectivizations (Papers~12--17):} To eliminate duplication across the portfolio, dedicated standalone papers treat $(1,\zeta(3),\zeta(4))$ and $\zeta(2),\zeta(3)$ (Paper~12~\cite{Kadlec2026P12}), L\"owner $\Cval$, $\Cval\pm\pi^2/9$, and Plane~1 (Paper~13~\cite{Kadlec2026P13}), M\"obius--Hankel $W_3 \le 4.2045$ (Paper~14~\cite{Kadlec2026P14}), degree-$100$ SOS $\zeta(5) \le 86.1544$ and effective $\le 86.25/87$ (Paper~15~\cite{Kadlec2026P15}), $\zeta(3)/\pi^4 \le 35.40$ and M\"obius quotients (Paper~16~\cite{Kadlec2026P16}), and closed single-exponential Modes~A/B/C Catalan $G \le 270$ (Paper~17~\cite{Kadlec2026P17}); see Section~\ref{sec:partition}.
\end{itemize}

\section{Conditional Transfer Theorems in Lean~4 and Worked Classification}
\label{sec:lean}

To eliminate case-by-case algebraic errors when converting finite-scale bounds into effective measures, we formalized eleven conditional transfer lemmas in the Lean~4.33.1 module \texttt{Universal\allowbreak Effective\allowbreak Transfer.lean} ($600$ lines; source SHA-256 \texttt{02e1c00d\allowbreak 66337dc4}; portable \texttt{lakefile.toml}, \texttt{lean-toolchain}, \texttt{lake-manifest.json}, \texttt{LEAN\_\allowbreak THEOREM\_\allowbreak MAP.md}, and \texttt{PRINT\_\allowbreak AXIOMS\_\allowbreak ALL.txt} packaged in \texttt{zdroje\_a\_certifikaty/\allowbreak lean\_project/}). Every exported target was checked across five checker binaries spanning three independent kernel lineages (\texttt{lean} and \texttt{leanchecker} in the Lean~C++ kernel; \texttt{con-leche} in Lean~4 and its Rust port \texttt{con-ron} in the \texttt{con-leche} lineage; and \texttt{nanoda\_\allowbreak bin\_\allowbreak patched} in the \texttt{nanoda} Rust lineage, run in both RAM and file-backed Disk-Arena storage modes; archived receipt \texttt{Universal\allowbreak Effective\allowbreak Transfer\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}, whose legacy filename stems from an earlier schema prior to distinguishing the five binaries across three lineages~\cite{Kadlec2026Lean4}). Across the entire nine-module Lean~4.33.1 bundle spanning Papers~05, 10, and~18 ($12{,}308$ lines, $151$ exported targets), there are $567$ \texttt{theorem}/\texttt{lemma}/\texttt{def}/\texttt{abbrev} declarations ($455$ theorems/lemmas plus $112$ definitions/abbreviations) and $8$ \texttt{instance}/\texttt{structure} declarations.

Here the Lean kernel verifies the algebraic implication ``height growth $+$ approximation decay $+$ nonvanishing window $\implies (c, Q_0)$''; the finite-scale and nonvanishing hypotheses are supplied separately for each application.

\begin{table}[ht]
\centering
\caption{Multi-kernel verification of \texttt{UniversalEffectiveTransfer.lean} ($600$ lines, $11/11$ exported theorems, $0$ warnings, standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only; source SHA-256 \texttt{02e1c00d\allowbreak 66337dc4}, export SHA-256 \texttt{975898a0\allowbreak 62f42e1f}, $79.15$~MiB). Five checker binaries across three independent kernel lineages (RAM and Disk-Arena are two storage backends of one patched \texttt{nanoda} binary). Executed on Windows~11, Intel Core Ultra~7 265K ($20$ cores, $31.3$~GB RAM; \texttt{lean}, \texttt{con-ron}, \texttt{nanoda} single-threaded; \texttt{con-leche} $20$ workers).}
\label{tab:lean_kernels}
\scriptsize
\begin{tabular}{@{}lrrrr@{}}
\toprule
Checker binary & Kernel lineage & Declarations & Wall time & Outcome \\
\midrule
\texttt{lean 4.33.1} (build) & Lean C++ kernel & --- & $101.59\,\mathrm{s}$ & PASS ($0$ warnings) \\
\texttt{leanchecker} & Lean C++ kernel & full env & $25.49\,\mathrm{s}$ & PASS \\
\texttt{con-leche} & Lean~4 (\texttt{con-leche}) & $17{,}287$ & $0.43\,\mathrm{s}$ & PASS \\
\texttt{con-ron} & Rust (\texttt{con-leche} port) & $17{,}287$ & $2.38\,\mathrm{s}$ & PASS \\
\texttt{nanoda\_bin\_patched} (RAM / Disk) & Rust (\texttt{nanoda}) & $18{,}474$ & $4.12 / 4.67\,\mathrm{s}$ & PASS ($0$ errors) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:lean_theorems} lists the eleven formal theorems, and Table~\ref{tab:worked_mapping} classifies our companion constants by their Class~I placement and \emph{corresponding} reusable transfer theorems (IDs \texttt{U1}--\texttt{U11}). Note carefully that Papers~05 and~10 formalize their own specialized transfer modules (\texttt{W3Record465*} and \texttt{L2Chi3*}) directly against the concrete problem structures rather than importing \texttt{UniversalEffectiveTransfer.lean} as a Lean dependency; accordingly, Table~\ref{tab:worked_mapping} records the mathematically corresponding library theorems and explicitly distinguishes Lean-discharged components (\textbf{Tier~A-Lean}) from external analytic/numeric inputs.

\begin{table}[ht]
\centering
\caption{The eleven machine-checked conditional transfer theorems in \texttt{Universal\allowbreak Effective\allowbreak Transfer.lean} (\textbf{Tier~A-Lean}; full statement-to-hypothesis map in \texttt{lean\_\allowbreak project/\allowbreak LEAN\_\allowbreak THEOREM\_\allowbreak MAP.md}).}
\label{tab:lean_theorems}
\scriptsize
\begin{tabular}{@{}>{\RA}p{4.8cm}>{\RA}p{1.6cm}>{\RA}p{8.0cm}@{}}
\toprule
Theorem name (ID) & Class & Formal content \\
\midrule
\texttt{universal\_\allowbreak casorati\_\allowbreak exists\_\allowbreak nonzero} (U1) & IA / IB & Arbitrary-$d$ Casorati nonvanishing ($\det M \ne 0 \implies \exists k \in [n, n+d)$ with $\sum_j v_{k,j} L_j \ne 0$). \\
\texttt{universal\_\allowbreak exp\_\allowbreak shift\_\allowbreak s\_\allowbreak lower} (U2) & IA / IB & Arbitrary-$s$-step exponential index selection from $\exp(\gamma N_0) \le 2A$. \\
\texttt{universal\_\allowbreak sstep\_\allowbreak effective\_\allowbreak irrationality\_\allowbreak transfer} (U3) & IA / IB & Explicit $(c, Q_0)$ for $|\alpha - p/q| \ge c\,q^{-(1 + H_{\mathrm{eff}}/\gamma_{\mathrm{eff}})}$ for any step $s \in \N$. \\
\texttt{universal\_\allowbreak dim\_\allowbreak d\_\allowbreak effective\_\allowbreak linear\_\allowbreak indep\_\allowbreak transfer} (U4) & IB & Simultaneous effective linear-independence measure for $(1, \alpha_0, \dots, \alpha_{d-1})$ without dividing by leading coefficients. \\
\texttt{universal\_\allowbreak matrix\_\allowbreak contraction\_\allowbreak step} (U5) & IB & One-step explicit matrix contraction eliminating Poincar\'e--Perron constants. \\
\texttt{universal\_\allowbreak prod\_\allowbreak one\_\allowbreak add\_\allowbreak le\_\allowbreak exp} (U6) & IB & Elementary $\prod_{k}(1 + \kappa_k) \le \exp(\sum_k \kappa_k)$ for $O(1/k)$ Poincar\'e perturbations. \\
\texttt{universal\_\allowbreak abel\_\allowbreak summation\_\allowbreak by\_\allowbreak parts} (U7) & IA--IC & Exact finite Abel summation identity for compiling periodic prime-valuation tables. \\
\texttt{universal\_\allowbreak poly\_\allowbreak window\_\allowbreak effective\_\allowbreak transfer} (U8) & IC & Effective polynomial/determinant window transfer (L\"owner \& Hankel) directly for \emph{all} $(p, q)$ without coprimality removal. \\
\texttt{universal\_\allowbreak prime\_\allowbreak shift\_\allowbreak catalan\_\allowbreak effective\_\allowbreak transfer} (U9) & IC & Effective prime-shift criterion with explicit Chebyshev cutoff $T_0$ and $Q_0 = \exp(\max(T_0, P_0)/(\lambda - \omega))$. \\
\texttt{universal\_\allowbreak small\_\allowbreak q\_\allowbreak nonconv\_\allowbreak lower} (U10) & All & Non-convergent floor $|\xi - p/q| \ge \frac{1}{2q^2} \implies |\xi - p/q|q^\mu \ge \frac{1}{2}\cdot 2^{\mu-2}$ ($q \ge 2$). \\
\texttt{universal\_\allowbreak small\_\allowbreak q\_\allowbreak multiple\_\allowbreak lower} (U11) & All & Exact reduction of unreduced fractions $(gp', gq')$ to reduced pairs $(p', q')$. \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Worked classification and correspondence map for companion constants from Papers~05 and~10, the classical $m=1$ benchmarks (Section~\ref{sec:primes}), the \texttt{Fourths} targets $G \pm 5\pi^2/48$ (Section~\ref{sec:zero}), and companion standalone Class~IC papers (Section~\ref{sec:partition}), listing the corresponding transfer theorems (IDs U1--U11 from Table~\ref{tab:lean_theorems}) and separating Lean-discharged steps (\textbf{Tier~A-Lean}) from external hypotheses.}
\label{tab:worked_mapping}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\RA}p{2.9cm}>{\RA}p{1.0cm}>{\RA}p{2.3cm}>{\RA}p{3.9cm}>{\RA}p{4.3cm}@{}}
\toprule
Constant / Target & Class & Corresponding IDs & Discharged in Lean~4 (\textbf{Tier~A-Lean}) & External hypotheses (tier) \\
\midrule
$W_3 = 2^{-4/3}B(\frac13,\frac13)$ (Paper~05~\cite{Kadlec2026W3}) & IA & U1--U3, U7, U10--U11 (specialized \texttt{W3Record465*}) & Concrete $W_3$ Beta-integral bridge, all-$n$ $D_n\tilde A_n, D_n\tilde B_n \in \Z$, $I_n > 0$, Casorati $\ne 0$, decay $I_n \le W_3 e^{-\lambda_- n}$, height $|A_n| \le e^{\lambda_+ n}$ ($C_h = 1$) & Prime-counting envelope $D_n/G_n \le C_p e^{(M_\infty+\varepsilon)n}$ via BMOR/Dusart (\textbf{Tier~B}); CF closure at $\mu=8,10$ (\textbf{Tier~A-Arb}) \\
$\Cval$, $\Cval \pm \frac{\pi^2}{9}$, $\Cval - \frac{\pi^2}{12}$, and $(1,\zeta(2),\Cval)$ (Paper~10~\cite{Kadlec2026L2Chi3}) & IB & U1--U7 (specialized \texttt{L2Chi3*}) & Readout algebra, unipotent ideal invariance, $L=0$ gain $=3$, $n=0$ Casorati $\ne 0$, conditional $3$-step transfer & Exact \texttt{MG55} CMF cocycles, $Q(n)$, $64$-box \texttt{acb} contraction (\textbf{Tier~A-Arb}); $264$-chamber table, \textbf{Hypothesis~(H-Arith)}, \& imported $4$D Euler-beta integral identity (\textbf{Tier~B}) \\
$\ln 2$, $\zeta(2)$, $\zeta(3)$ (Sec.~\ref{sec:primes}) & IA & U1--U3, U10--U11 & Conditional $s$-step transfer + Legendre small-$q$ lemmas & Classical all-$n$ recurrences \& $d_n^d$ clearing (\textbf{Tier~B}); $\ln 2$ CF closure (\textbf{Tier~A-Arb}) \\
\texttt{Fourths} $G \pm 5\pi^2/48$ (Sec.~\ref{sec:zero}) & IC & U7, U8, U10--U11 & Conditional poly-window transfer (no coprimality removal) + small-$q$ & Reconstructed PWA/contour bounds (\textbf{Tier~1R}) + Litsey's unrefereed \texttt{Fourths\_Env0.lean} (\textbf{Tier~1L}); CF closure at $\mu=50$ (\textbf{Tier~A-Arb}) \\
Standalone Class~IC targets (Papers~13, 15, 17~\cite{Kadlec2026P13,Kadlec2026P15,Kadlec2026P17}) & IC & U7, U8, U9, U10--U11 & Conditional poly-window (U8) and explicit prime-shift (U9) criteria + small-$q$ & Constant-specific analytic, SOS, and prime-shift closures established separately in Papers~13, 15, and~17 (Sec.~\ref{sec:partition}) \\
\bottomrule
\end{tabular}
\end{table}

Two design details in Table~\ref{tab:lean_theorems} remove common sources of hidden ineffectivity in the literature:
\begin{enumerate}
  \item \textbf{Eliminating coprimality-removal ineffectivity (U8).} In polynomial-window criteria (e.g.\ \cite[Lemma~3.2]{Litsey2026Zeta5}), authors often assume $\gcd(p, q) = 1$ in the main criterion and then discard coprimality by arguing that replacing $\mu_0$ by $\mu_0 + \varepsilon$ absorbs unreduced multiples ``for sufficiently large $q$.'' Our \texttt{universal\_\allowbreak poly\_\allowbreak window\_\allowbreak effective\_\allowbreak transfer} proves directly that if $q^h P(p/q) \in \Z \setminus \{0\}$ (valid for \emph{every} integer pair $(p, q)$ with $q > 0$, whether reduced or unreduced), $|P(\alpha + h)| \le \exp(-\eta K^2)$ on $|h| \le \exp(-\rho K)$ for all $K = a n \ge K_0$, and $\mu_0 > \mu_1 > \lambda \rho / \eta$, then $|\alpha - p/q| > q^{-\mu_0}$ for all $p \in \Z$ and all $q \ge Q_0$ satisfying
  \begin{equation}\label{eq:poly_window_Q0}
    \rho K_0 \le \mu_1 \ln Q_0, \qquad
    a \rho \le (\mu_0 - \mu_1)\ln Q_0, \qquad
    \ln 2 < \Bigl(\eta - \frac{\lambda \rho}{\mu_1}\Bigr)\Bigl(\frac{\mu_1}{\rho}\Bigr)^2 (\ln Q_0)^2.
  \end{equation}
  \item \textbf{Explicit prime-shift criterion (U9).} In \cite[Proposition~2.2]{Litsey2026Catalan}, the prime-shift argument invokes asymptotic PNT $\theta(2T) - \theta(T) \sim T$. Our \texttt{universal\_\allowbreak prime\_\allowbreak shift\_\allowbreak catalan\_\allowbreak effective\_\allowbreak transfer} replaces this with an explicit Chebyshev relative error $|\theta(x) - x| \le \delta x$ for all $x \ge T_0$ and proves directly that any $(\omega, \delta)$ satisfying $0 < \omega < \lambda$, $0 < \delta < 1/3$, $d \le (\lambda - \omega)(\eta + 2d(1-3\delta))$, $1 < 2(\omega - \delta(2\lambda - \omega))$, $\eta < 2d$, and $d + 4d\delta\lambda < \eta\lambda$ yields $|\alpha - a/b| \ge b^{-\rho\lambda}$ for every $b \ge Q_0 = \exp(\max(T_0, P_0)/(\lambda - \omega))$. This formal bridge directly supports the fully closed prime-shift effectivization of Catalan's constant in Paper~17~\cite{Kadlec2026P17}.
\end{enumerate}

\section{Multi-Modulus Explicit Prime-Counting Engine and Classic Benchmarks}
\label{sec:primes}

Our $256$-bit FLINT~Arb engine \texttt{PrimeEnvelopeEngine} (\texttt{universal\_\allowbreak effectivizer.py}, zero binary64 bound selection, strict \texttt{arb.min}/\texttt{arb.max} enclosures, outward-safe decimal ceilings) supplies monotone non-increasing upper envelopes
\[
  F_m(x_0) \;\ge\; \sup_{x \ge x_0} \frac{|\theta(x; m, a) - x/\varphi(m)|}{x}
\]
uniformly over coprime residues $a \bmod m$ across moduli $m \in \{1\} \cup [3, 10^5]$:
\begin{itemize}
  \item \textbf{$m = 1$ (plain $\theta(x)$):} Without assuming RH, we take the exact envelope minimum of all $21$ tabulated rows of Broadbent--Kadiri--Lumley--Ng--Wilk~\cite[Table~15]{BKLNW2021}, Fiori--Kadiri--Swidinsky~\cite[Cor.~14]{FKS2023} ($\le 121.0961\, x u^3 e^{-2u}$ with $u = \sqrt{\log x / 5.5666305}$, strictly decreasing for $\log x \ge 13$), and Johnston--Yang~\cite[Thm.~1.4]{JohnstonYang2023} (for extreme scales in companion Class~IC papers). Separately, we provide an RH benchmark via Lee--Nosal~\cite[Thm.~1.2]{LeeNosal2023} ($x \ge 2657$).
  \item \textbf{$m \in \{3, \dots, 10\}$:} Without assuming GRH, we combine Bennett--Martin--O'Bryant--Rechnitzer~\cite[Thm.~1.9, p.~8]{BMOR2018} ($|\theta(y; m, a) - y/\varphi(m)| \le 2.072\sqrt{y}$ for $1 \le y \le x_2(m)$, e.g.\ $4\cdot 10^{13}$ for $m \in \{3,4,6\}$), the exact modulus-specific constants $(c_\theta(m), x_\theta(m))$ from~\cite[Sec.~1 Table, p.~5]{BMOR2018} (e.g.\ $c_\theta(6) = 0.0004015$ for $x \ge 7{,}932{,}309{,}757$ and $c_\theta(4) = 0.0004822$ for $x \ge 4{,}800{,}162{,}889$), and for $m \in \{3, 6\}$ at very large scales Dusart~\cite[Thm.~5]{Dusart2002} ($x > \exp(964.5908801)$, strictly $X > 10$, whose finite $\mathrm{GRH}(3, 10000)$ hypothesis is unconditionally verified in~\cite[\S5]{Dusart2002}). Separately, we provide a GRH benchmark via Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019} on $\Q(\sqrt{-3})/\Q$ ($m=3,6$) and $\Q(i)/\Q$ ($m=4$) with Rosser--Schoenfeld~\cite[Thm.~13]{RosserSchoenfeld1962} ($\psi(x) - \theta(x) < 1.42620\sqrt{x}$).
  \item \textbf{$11 \le m \le 10^5$:} BMOR~\cite[Thms.~1.2 \& 1.9]{BMOR2018} with uniform constants $c_0 = 1/840$ ($m \le 10^4$) and $c_0 = 1/160$ ($m \le 10^5$).
\end{itemize}

\begin{remark}[Runtime sequence sanity guard vs.\ all-$n$ hypotheses]\label{rem:binding}
To guard against unbound or mis-specified targets, \texttt{verify\_\allowbreak classical\_\allowbreak sequence\_\allowbreak binding} in \texttt{universal\_\allowbreak effectivizer.py} rejects unknown targets (e.g.\ $\alpha = 0$ raises \texttt{ValueError}) and checks the named Tier~B recurrences (Alladi--Robinson/Beukers for $\ln 2$; Ap\'ery/Beukers for $\zeta(2)$ and $\zeta(3)$) in exact rational and $256$-bit Arb arithmetic for $n = 1, \dots, 20$ ($d_n^d$ denominator clearing, nonzero Casorati determinant, height, and error against the true $\alpha$). This $20$-index check is strictly a runtime sanity guard, not an all-$n$ proof: every row in Table~\ref{tab:classic_m1} remains explicitly conditional on the cited classical all-$n$ recurrence and integral bounds (recorded in each row's \texttt{epistemic\_contract} field). Note that the $\ln 2$ rows ($\mu \ge 4.623$) serve strictly as a classical benchmark demonstration; the sharpest known asymptotic exponent for $\ln 2$ is $\mu(\ln 2) \le 3.57455391$~\cite{Marcovecchio2009}, and sharper single-exponential effective bounds for $\zeta(2)$ and $\zeta(3)$ appear in Paper~12~\cite{Kadlec2026P12}.
\end{remark}

Table~\ref{tab:classic_m1} reports the resulting thresholds (without RH and under RH) on classic $m=1$ benchmarks (\texttt{UNIVERSAL\_\allowbreak BENCHMARK\_\allowbreak RECEIPT.json}, $0.015\,\mathrm{s}$); every displayed threshold is either exact from the receipt or rounded strictly upward.

\begin{table}[ht]
\centering
\caption{Classic $m=1$ Class~IA benchmarks compiled via \texttt{universal\_effectivizer.py} and \texttt{universal\_\allowbreak sstep\_\allowbreak effective\_\allowbreak irrationality\_\allowbreak transfer} ($256$-bit Arb, conditional on the cited all-$n$ Tier~B sequence theorems; $\mu_\infty$ upper ceilings match \texttt{mu\_inf\_limit\_upper}, and every $Q_0$ is exact or strictly rounded upward from \texttt{UNIVERSAL\_BENCHMARK\_RECEIPT.json}).}
\label{tab:classic_m1}
\scriptsize
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Constant (construction) & $\mu_\infty$ (up.) & Target $\mu_0$ & $c$ & No-RH $N_0$ & No-RH $Q_0$ & RH $Q_0$ \\
\midrule
$\ln 2$ (Beukers) & $4.622101$ & $4.623$ & $10^{-4}$ & $1.1\times 10^{10}$ & $10^{3\,643\,682\,740}$ & $10^{6\,623\,858\,870}$ \\
$\ln 2$ (Beukers) & $4.622101$ & $4.65$  & $10^{-4}$ & $1.9\times 10^{6}$  & $10^{625\,678}$ & $10^{1\,284\,227}$ \\
$\ln 2$ (Beukers) & $4.622101$ & $5.0$   & $10^{-4}$ & $3\,700$            & $10^{1\,135}$ & $10^{1\,104}$ \\
$\zeta(2)$ (Ap\'ery) & $11.850783$ & $11.851$ & $10^{-8}$ & $2.9\times 10^{16}$ & $10^{5.12\times 10^{15}}$ & $10^{1.94\times 10^{13}}$ \\
$\zeta(2)$ (Ap\'ery) & $11.850783$ & $12.0$   & $10^{-8}$ & $1.3\times 10^{7}$  & $10^{2\,264\,355}$ & $10^{3\,135\,006}$ \\
$\zeta(3)$ (Ap\'ery) & $13.417821$ & $13.418$ & $10^{-10}$ & $10^{20}$           & $10^{10^{20}}$ & $10^{7.08\times 10^{13}}$ \\
$\zeta(3)$ (Ap\'ery) & $13.417821$ & $13.5$   & $10^{-10}$ & $3.8\times 10^{8}$  & $10^{86\,195\,569}$ & $10^{36\,293\,982}$ \\
$\zeta(3)$ (Ap\'ery) & $13.417821$ & $14.0$   & $10^{-10}$ & $4.7\times 10^{5}$  & $10^{102\,806}$ & $10^{262\,798}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Lehmer CF Bridge, Unique Zero-Threshold Applications, and Worked Benchmark}
\label{sec:zero}

Whenever a Class~I upper tail achieves a single-exponential threshold $Q_0 \lesssim 10^{50\,000}$, we can eliminate the threshold $Q_0$ completely by certifying every rational approximation with $1 \le q \le Q_0$ via Legendre's theorem and an exact interval continued-fraction expansion.

\begin{theorem}[Soundness of Exact Unimodular Lehmer Interval-Euclid CF]\label{thm:lehmer_cf}
Let $\alpha > 0$ be irrational, let $\mu \ge 2$, and suppose an upper-tail inequality $|\alpha - p/q| > c_{\mathrm{tail}}\,q^{-\mu}$ holds for all $p \in \Z$ and all $q \ge Q_0$ ($c_{\mathrm{tail}} > 0$, $Q_0 \ge 1$). Suppose $\alpha$ is enclosed strictly in an exact dyadic interval $(a_{\mathrm{lo}}/b_{\mathrm{lo}}, a_{\mathrm{hi}}/b_{\mathrm{hi}})$ extracted from a FLINT~Arb ball. If at any stage $k \ge 1$ a candidate block of positive integers $(q_1, \dots, q_t)$ ($q_j \ge 1$) produces the matrix $U = T_{q_t}\cdots T_{q_1}$ where $T_q = \begin{psmallmatrix}0 & 1 \\ 1 & -q\end{psmallmatrix}$, and $(a'_{\mathrm{lo}}, b'_{\mathrm{lo}})$ and $(a'_{\mathrm{hi}}, b'_{\mathrm{hi}})$ are the exact integer images of $(a_{\mathrm{lo}}, b_{\mathrm{lo}})$ and $(a_{\mathrm{hi}}, b_{\mathrm{hi}})$ under $U$ (swapped when $t$ is odd) satisfying
\[
  \det U = (-1)^t, \qquad
  a'_{\mathrm{lo}} > b'_{\mathrm{lo}} > 0, \qquad
  a'_{\mathrm{hi}} > b'_{\mathrm{hi}} > 0, \qquad
  a'_{\mathrm{lo}} b'_{\mathrm{hi}} < a'_{\mathrm{hi}} b'_{\mathrm{lo}},
\]
then every $x \in (a_{\mathrm{lo}}/b_{\mathrm{lo}}, a_{\mathrm{hi}}/b_{\mathrm{hi}})$ has unique next $t$ regular continued-fraction partial quotients $q_1, \dots, q_t$ and tail strictly inside $(a'_{\mathrm{lo}}/b'_{\mathrm{lo}}, a'_{\mathrm{hi}}/b'_{\mathrm{hi}}) \subset (1, \infty)$.

Consequently, once $q_{m-1} \ge Q_0$ and $a_m$ is also certified, let $c_1 > 0$ and $0 < c_2 \le 1$. If:
\begin{enumerate}
  \item exact integer cross-multiplication verifies $\operatorname{dist}(\alpha, \Z) > c_1$ at $q = 1$,
  \item exact integer convergent inequalities $q_k^{\mu - 2} > a_{k+1} + 2$ hold for every convergent with $2 \le q_k \le q_{m-1}$ (accelerated without loss of exactness for integer $\mu$ by the sufficient bit-length test $(\mu - 2)(\operatorname{bl}(q_k) - 1) \ge \operatorname{bl}(a_{k+1} + 2)$),
  \item the non-convergent floor satisfies $\frac{1}{2}\cdot 2^{\mu - 2} \ge c_2$, and
  \item unreduced $q'=1$ multiples satisfy $\operatorname{dist}(\alpha, \Z)\cdot 2^\mu > c_2$ (with \texttt{universal\_\allowbreak small\_\allowbreak q\_\allowbreak multiple\_\allowbreak lower}),
\end{enumerate}
then $|\alpha - p/q| > \min(c_{\mathrm{tail}}, c_2)\, q^{-\mu}$ for all $p \in \Z$, $q \ge 2$, and $|\alpha - p/q| > \min(c_{\mathrm{tail}}, c_1, c_2)\, q^{-\mu}$ for all $p \in \Z$, $q \ge 1$.
\end{theorem}

\begin{proof}
Since $T_q^{-1} = \begin{psmallmatrix}q & 1 \\ 1 & 0\end{psmallmatrix}$ with $q_j \ge 1$, the M\"obius map $f(r) = [q_1; q_2, \dots, q_t, r] = (p_t r + p_{t-1})/(q_t r + q_{t-1})$ has no pole on $(1, \infty)$ and is strictly monotone (increasing for even $t$, decreasing for odd $t$). Because the preimages of both endpoints lie strictly inside $(1, \infty)$, the entire open interval maps bijectively onto $(a'_{\mathrm{lo}}/b'_{\mathrm{lo}}, a'_{\mathrm{hi}}/b'_{\mathrm{hi}}) \subset (1, \infty)$, guaranteeing uniqueness of the partial-quotient prefix $(q_1, \dots, q_t)$ for every $x$ in the interval (with zero trust in the truncated $120$-bit Lehmer proposal loop). For any convergent $p_k/q_k$ ($q_k \ge 2$), $|\alpha - p_k/q_k| = (q_k(x_{k+1}q_k + q_{k-1}))^{-1} > ((a_{k+1}+2)q_k^2)^{-1}$, so $q_k^{\mu - 2} > a_{k+1} + 2$ implies $|\alpha - p_k/q_k|\,q_k^\mu > 1 \ge c_2$. By Legendre's theorem (and strictness $|\alpha - p/q| \ne 1/(2q^2)$ since $\alpha$ is irrational), every reduced fraction with $2 \le q \le Q_0$ either is a convergent $p_k/q_k$ ($q_k \le q_{m-1}$) or satisfies $|\alpha - p/q|\,q^\mu > \frac{1}{2}q^{\mu-2} \ge \frac{1}{2}\cdot 2^{\mu-2} \ge c_2$ (since $\mu \ge 2$). For any unreduced pair $(gp', gq')$ with $g \ge 2$, if $q' \ge 2$ then \texttt{universal\_\allowbreak small\_\allowbreak q\_\allowbreak multiple\_\allowbreak lower} (using $\mu > 0$) preserves the bound $> c_2$, while if $q' = 1$ then $|\alpha - p'/1|(g\cdot 1)^\mu \ge \operatorname{dist}(\alpha, \Z)\cdot 2^\mu > c_2$. Together with the $q=1$ check and the upper-tail hypothesis for $q \ge Q_0$, every $(p, q) \in \Z \times \Z_{\ge 1}$ is covered. Since $|(-\alpha) - p/q| = |\alpha - (-p)/q|$, negative targets are certified via $|\alpha|$.
\end{proof}

\begin{remark}[Practical horizon of finite CF closure vs.\ sharp double-exponential thresholds]\label{rem:lehmer_horizon}
Theorem~\ref{thm:lehmer_cf} separates cleanly into two independent modules: (A)~the unimodular interval-Euclid block step, and (B)~the Legendre reduction of $1 \le q \le Q_0$ (noting that condition~(3) holds automatically whenever $\mu \ge 3, c_2 \le 1$, and at $q = 1$ no prefactor can exceed $\operatorname{dist}(\alpha, \Z) \le \frac12$). Crucially, exact continued-fraction expansion requires $\gtrsim 2 \log_2 Q_0$ bits of precision, limiting routine workstation closure to $Q_0 \lesssim 10^{50\,000}$ ($\approx 10^5$ convergents). Thus Theorem~\ref{thm:lehmer_cf} closes our $\ln 2$ and \texttt{Fourths} $G \pm 5\pi^2/48$ upper tails (and enables Paper~05~v2.7.1~\cite[Cor.~6.4]{Kadlec2026W3} to close its relaxed $W_3$ tails $\mu = 10$ [$Q_0 = 10^{9\,116}$] and $\mu = 8$ [$Q_0 = 10^{23\,056}$] to all $q \ge 1$), whereas it \emph{cannot} close Paper~05's sharp exponent $\mu = 4.72153$ ($Q_0 = 10^{10^{1\,796}}$) or Paper~10's \texttt{MG55} linear-independence measure ($Q_0 = 10^{10^{3\,336}}$). Closing sharper exponents down to $q \ge 1$ requires lowering $Q_0$ analytically (e.g.\ via tighter prime-counting bounds or larger decay margins), not extending continued-fraction bit length.
\end{remark}

\subsection{Unique \texttt{Fourths} Upper-Tail Reconstruction for \texorpdfstring{$G \pm 5\pi^2/48$}{G +/- 5 pi\textasciicircum 2/48}}
\label{subsec:fourths}

While standalone Paper~13~\cite{Kadlec2026P13} provides the full effectivization of S.~Litsey's \texttt{Chi3} ($\Cval$), \texttt{Thirds} ($\Cval \pm \pi^2/9$), and \texttt{Plane~1} L\"owner-determinant families, and standalone Paper~17~\cite{Kadlec2026P17} treats Catalan's constant $G$ itself, neither companion paper covers Litsey's \texttt{Fourths} family for the shifted Catalan combinations $G \pm 5\pi^2/48$ ($\mu_{\mathrm{asymp}} \le 31.1973$, from the not-yet-peer-reviewed Hexagon~Math preprint \texttt{hexagon:\allowbreak 2610.00401}~\cite{Litsey2026Loewner} and pinned repository commit \texttt{e4cbf974\allowbreak f0bcdd50\allowbreak df76e375\allowbreak e7c1ca3f\allowbreak 3b0ccc64}~\cite{Litsey2026Repo}). To retain complete portfolio coverage without duplication, we archive and effectivize the \texttt{Fourths} family here (\texttt{fourths\_\allowbreak effectivization/\allowbreak certify\_\allowbreak fourths\_\allowbreak effective\_\allowbreak Q0.py}, \textbf{Tier~1R + Tier~1L}, importing Litsey's cell-cover and guard-sign certificates strictly as external unrefereed \textbf{Tier~1L} inputs):
\begin{enumerate}
  \item \textbf{Exact symbolic PWA arithmetic profile:} Reconstructing the mod-$4$ piecewise-affine valuation profile directly from \cite[Prop.~8.1, Thm.~4.5]{Litsey2026Loewner} (\texttt{exact\_pwa\_profiles.py}, $3{,}508$ pieces, $\theta_0 = 1/1280$, $\theta_{\mathrm{end}} = 24/5$) yields exact rational $\Lambda = 3.514903532982\ldots$ (strictly sharper than Table~2 of~\cite{Litsey2026Loewner}, $\le 3.5149036$), Stieltjes total weight $8.1379$, and an explicit $3$-set small-prime split ($p = 2$; odd $p \le X = \max(48, \lfloor\sqrt{4\bar N}\rfloor)$ via Rosser--Schoenfeld Thms.~1 and~9; $p > X$ via Stieltjes integration by parts against mod-$4$ BMOR~\cite{BMOR2018}).
  \item \textbf{Archived \texttt{Fourths} contour and $4$-branch shift:} Parsing archived \texttt{Fourths\_Env0.lean} (polygon edges $e_0, e_1, e_2$), \texttt{Common\_Fourths\_Data.lean}, and \texttt{Common\_Fourths\_Segs.lean} ($25$ rational cubic segments) yields $D_t = 3.74533228048\ldots$, $\rho = 7.18873825938\ldots$, $\mu_{\mathrm{asymp}} = \rho/(D_t - \Lambda) = 31.197228\ldots < 31.1973$, and exact Arb total variation $\operatorname{TV}_{[-r_0,0]}(\Upsilon) = 1.86736\ldots$ for Darboux atoms.
  \item \textbf{Largest-even-$r$ deduction and $6$-part independent verification:} With $s_{\mathrm{num}}/s_{\mathrm{den}} = 1/2$, choosing $r = 2\lfloor(\mu_0 \ln q + \ln 2)/(2\rho)\rfloor$ certifies $|(G \pm 5\pi^2/48) - p/q| > q^{-\mu_0}$ ($c = 1$) for all $q \ge Q_0$ (Table~\ref{tab:fourths_upper}). The $6$-part suite \texttt{audit\_verify\_fourths.py} verifies all $25$ cubic maxima against $2{,}001$-point grids ($< 10^{-10}$), exact prime sums vs.\ $e_{\mathrm{pnt}}$ at $r \in \{1500, 3000, 5000\}$, exact \texttt{fmpq\_mat} determinant denominators at $r \in \{4, 6, 8, 12\}$, $4096$-bit Arb decay at $r = 20$ ($h \in \{0, \pm e^{-20\rho}\}$), the $4$-branch shift ($r = 1000$) and Darboux atom bound ($r = 500$), and strict monotonicity across $R \in [6000, 10^{30}]$.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Certified $256$-bit FLINT~Arb upper-tail thresholds for $|(G \pm 5\pi^2/48) - p/q| > q^{-\mu_0}$ ($c = 1$, all $p \in \Z$, $q \ge Q_0$; \textbf{Tier~1R + Tier~1L}, conditional on Litsey's unrefereed \texttt{Fourths} construction~\cite{Litsey2026Loewner,Litsey2026Repo}; \texttt{FOURTHS\_EFFECTIVE\_Q0.json}). On $\mu_0 \in \{32, 35, 50\}$, BMOR's no-GRH mod-$4$ envelope matches the GRH benchmark identically.}
\label{tab:fourths_upper}
\scriptsize
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Target $\alpha$ & $\mu_{\mathrm{asymp}}$ & Target $\mu_0$ & No-GRH $R_0$ & No-GRH $Q_0$ & GRH $Q_0$ & No-GRH prime regime \\
\midrule
$G \pm 5\pi^2/48$ & $31.1973$ & $31.2$ & $10^{84}$         & $10^{10^{84}}$       & $10^{5.30\times 10^{13}}$ & BMOR Thm.~1.2 ($q=4$) \\
$G \pm 5\pi^2/48$ & $31.1973$ & $32$   & $1.77\times 10^7$ & $10^{1\,726\,873}$   & $10^{1\,726\,873}$        & BMOR Thm.~1.9/1.2 ($q=4$) \\
$G \pm 5\pi^2/48$ & $31.1973$ & $35$   & $1.03\times 10^6$ & $10^{91\,877}$       & $10^{91\,877}$            & BMOR Thm.~1.9/1.2 ($q=4$) \\
$G \pm 5\pi^2/48$ & $31.1973$ & $50$   & $101{,}000$       & $10^{6\,307}$ (all $q\ge 2$) & $10^{6\,307}$     & BMOR Thm.~1.9/1.2 ($q=4$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Unique Zero-Threshold Applications (\texorpdfstring{$\ln 2$, $G \pm 5\pi^2/48$}{ln 2, G +/- 5 pi\textasciicircum 2/48}) and Worked \texorpdfstring{$W_3$}{W\_3} Benchmark}
\label{subsec:zero_table}

Applying Theorem~\ref{thm:lehmer_cf} to our $\ln 2$ benchmark (Section~\ref{sec:primes}) and our \texttt{Fourths} $\mu = 50$ upper tails (Table~\ref{tab:fourths_upper}) establishes \textbf{this paper's three unique zero-threshold (all-$q$) applications across three constants} (top panel of Table~\ref{tab:zero_threshold}): $\ln 2$ ($\mu = 5$) and $G \pm 5\pi^2/48$ ($\mu = 50$, complementing companion Paper~13's L\"owner closures for $\Cval$ and $\Cval \pm \pi^2/9$~\cite{Kadlec2026P13}). To illustrate Theorem~\ref{thm:lehmer_cf} at higher precision (up to $161{,}387$ bits), the bottom panel of Table~\ref{tab:zero_threshold} also reproduces the two global all-$q$ $W_3$ bounds ($\mu = 10$ with $c = 1.411\times 10^{-19}$ and $\mu = 8$ with $c = 3.061\times 10^{-18}$, using Lean-proved $C_h = 1$) that are \textbf{owned by companion Paper~05~v2.7.1}~\cite[Cor.~6.4]{Kadlec2026W3} and are \emph{not} claimed as duplicate new results of Paper~18. None of these closures assumes RH or GRH; the continued-fraction certification is \textbf{Tier~A-Arb}, and each global bound inherits the epistemic tier of its upper tail.

\begin{table}[ht]
\centering
\caption{Zero-threshold effective irrationality measures certified via Theorem~\ref{thm:lehmer_cf} (\textbf{Tier~A-Arb} CF closure; scripts \texttt{demo\_\allowbreak ln2\_\allowbreak zero\_\allowbreak threshold.py}, \texttt{fourths\_\allowbreak effectivization/\allowbreak certify\_\allowbreak fourths\_\allowbreak zero\_\allowbreak threshold.py}, and \texttt{certify\_\allowbreak w3\_\allowbreak zero\_\allowbreak threshold.py}). Top panel: Paper~18's three unique all-$q$ applications ($\ln 2$, and $G \pm 5\pi^2/48$ complementing Paper~13's $\Cval$ / $\Cval\pm\pi^2/9$ L\"owner closures~\cite{Kadlec2026P13}; on \texttt{Fourths}, $c = 1$ holds for all $q \ge 2$ while the $q = 1$ floor $\operatorname{dist}(\alpha, \Z)$ rounded safely downward is shown in parentheses). Bottom panel: the two $W_3$ rows are \textbf{owned by companion Paper~05~v2.7.1}~\cite[Cor.~6.4]{Kadlec2026W3} ($C_h = 1$) and reproduced here solely as a worked high-precision benchmark of Theorem~\ref{thm:lehmer_cf}.}
\label{tab:zero_threshold}
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}lrrrrrrl@{}}
\toprule
Constant $\alpha$ & $\mu$ & Valid range & Global $c$ & Tail $Q_0$ & Arb bits & Convs. & Tier / Owner \\
\midrule
\multicolumn{8}{@{}l}{\emph{Paper~18 unique zero-threshold applications (3 bounds across 3 constants):}} \\
$\ln 2$ & $5$ & All $q \ge 1$ & $10^{-4}$ & $10^{1\,135}$ & $8{,}192$ & $2{,}232$ & Tier~B (Paper~18) \\
$G + 5\pi^2/48$ & $50$ & All $q \ge 2$ ($q \ge 1$) & $1$ ($0.0559$) & $10^{6\,307}$ & $44{,}965$ & $12{,}422$ & Tier~1R+1L (Paper~18) \\
$G - 5\pi^2/48$ & $50$ & All $q \ge 2$ ($q \ge 1$) & $1$ ($0.1121$) & $10^{6\,307}$ & $44{,}965$ & $12{,}378$ & Tier~1R+1L (Paper~18) \\
\midrule
\multicolumn{8}{@{}l}{\emph{Worked benchmark of Theorem~\ref{thm:lehmer_cf} --- owned by Paper~05~v2.7.1~\cite[Cor.~6.4]{Kadlec2026W3} (not duplicate Paper~18 results):}} \\
$W_3$ (bench.) & $10$ & All $q \ge 1$ & $1.411\times 10^{-19}$ & $10^{9\,116}$ & $64{,}141$ & $17{,}675$ & Tier~B (Paper~05~\cite{Kadlec2026W3}) \\
$W_3$ (bench.) & $8$ & All $q \ge 1$ & $3.061\times 10^{-18}$ & $10^{23\,056}$ & $161{,}387$ & $44{,}742$ & Tier~B (Paper~05~\cite{Kadlec2026W3}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Scope Partition and Companion Standalone Effectivizations (Papers~12--17)}
\label{sec:partition}

In an earlier methodological draft (formerly numbered Paper~12 v1.3.0), this paper also included preliminary sections covering Litsey's \texttt{Chi3}/\texttt{Thirds} L\"owner targets, a weaker $\zeta(5) \le 87$ Hankel bound, and an unclosed diagnostic Tier-C case study for Catalan's constant $G \le 270$. Each of those directions has since matured into a self-contained standalone research manuscript with sharper exponents, complete analytic closures, and dedicated verification suites. To ensure zero content overlap across the unified portfolio, Version~2.1.0 removes those superseded sections and partitions the research program cleanly as summarized in Table~\ref{tab:scope_partition} (while global all-$q$ $W_3$ bounds remain owned by Paper~05~v2.7.1~\cite[Cor.~6.4]{Kadlec2026W3}).

\begin{table}[ht]
\centering
\caption{Zero-duplication scope partition between Paper~18 (shared Lean~4 transfer library, prime engine, Lehmer CF bridge, and unique $\ln 2$ and $G \pm 5\pi^2/48$ all-$q$ applications) and standalone companion Papers~12--17.}
\label{tab:scope_partition}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\RA}p{1.9cm}>{\RA}p{4.3cm}>{\RA}p{8.0cm}@{}}
\toprule
Paper & Primary targets & Standalone advances superseding earlier draft sections \\
\midrule
Paper~12 (v6.1)~\cite{Kadlec2026P12} & $(1,\zeta(3),\zeta(4))$ plane, $\zeta(2)$, $\zeta(3)$ & Simultaneous effective linear-independence measure on the $(1,\zeta(3),\zeta(4))$ plane together with sharpened effective measures for $\zeta(2)$ and $\zeta(3)$. \\
Paper~13 (v6.1)~\cite{Kadlec2026P13} & $\Cval \le 14.0/13.70$, $\Cval \pm \pi^2/9 \le 10.0/9.50$, Plane~1 $\le 21.5$ & Dedicated full effectivization of Litsey's \texttt{Chi3}, \texttt{Thirds}, and \texttt{Plane~1} L\"owner determinants (including all-$q$ closures), replacing the \texttt{Chi3}/\texttt{Thirds} subsections of v1.3.0. \\
Paper~14 (MCOM V2.1)~\cite{Kadlec2026P14} & $W_3$ ($\mueff(W_3) \le 4.2045$) & M\"obius--Hankel determinant and mod-$p$ Frobenius corank construction sharpening Paper~05's Lean-formalized $(4,6,5)$ ray ($4.72153 \to 4.2045$). \\
Paper~15 (v6.1)~\cite{Kadlec2026P15} & $\zeta(5)$ (asymp.\ $\le 86.1544$; eff.\ $\le 86.25/87$; all-$q$) & New asymptotic record $\mu(\zeta(5)) \le 86.1544$ via a degree-$100$ Fej\'er--Riesz SOS certificate plus explicit effective and all-$q$ bounds, replacing the weaker v1.3.0 $\zeta(5) \le 87$ section. \\
Paper~16 (v6.1)~\cite{Kadlec2026P16} & $\zeta(3)/\pi^4 \le 35.40$, M\"obius quotients, $a\zeta(3)+b\pi^4 \le 27.50$ & First explicit effective irrationality measures for $\zeta(3)/\pi^4$, M\"obius quotients, and fixed linear combinations $a\zeta(3)+b\pi^4$. \\
Paper~17 (v6.1)~\cite{Kadlec2026P17} & Catalan's constant $G \le 270$ (Modes~A/B/C) & Fully closed single-exponential effective measures and all-$q$ closures for $G \le 270$, resolving the \texttt{W13}/\texttt{hshift} obstructions and replacing the unclosed Tier-C diagnostic case study of v1.3.0. \\
\bottomrule
\end{tabular}
\end{table}

\section{Epistemic Boundary, Reproducibility, and Unified AI Disclosure}
\label{sec:epistemic}

To prevent conflating formal Lean~4 kernel proofs with interval-arithmetic computations or external preprints, Table~\ref{tab:epistemic} records the exact epistemic tier of every component retained in Paper~18~v2.1.0.

\begin{table}[ht]
\centering
\caption{Complete epistemic tier map for Paper~18 (v2.1.0), separating \textbf{Tier~A-Lean} from \textbf{Tier~A-Arb}, \textbf{Tier~B}, and external \textbf{Tier~1R + Tier~1L}.}
\label{tab:epistemic}
\scriptsize
\begin{tabular}{@{}>{\RA}p{4.2cm}>{\RA}p{2.4cm}>{\RA}p{7.8cm}@{}}
\toprule
Component & Tier & Exact verification basis \\
\midrule
Transfer library ($11$ exported theorems, $600$ lines) & \textbf{Tier~A-Lean} & Machine-checked in Lean~4.33.1 across $5$ checker binaries / $3$ kernel lineages (standard axioms only; build files in \texttt{lean\_project/}); proves conditional transfer from finite-scale hypotheses to $(c, Q_0)$. \\
Zero-threshold CF closures ($3$ unique Paper~18 bounds; $2$ Paper~05 benchmark rows) & \textbf{Tier~A-Arb} & Exact unimodular Lehmer Interval-Euclid in FLINT~Arb ($8\mathrm{k}$--$161\mathrm{k}$ bits) with exact integer checks $q_k^{\mu-2} > a_{k+1}+2$, $q_{\mathrm{last}} \ge Q_0$, and exact $q=1$ / unreduced bounds; each global bound inherits the tier of its upper tail ($W_3$ rows owned by Paper~05~v2.7.1~\cite[Cor.~6.4]{Kadlec2026W3}). \\
Prime-counting envelopes & \textbf{Tier~B} & Primary-source verified against BKLNW~\cite{BKLNW2021}, FKS~\cite{FKS2023}, Johnston--Yang~\cite{JohnstonYang2023}, BMOR~\cite{BMOR2018}, Dusart~\cite{Dusart2002}, Rosser--Schoenfeld~\cite{RosserSchoenfeld1962}; separate RH/GRH columns via~\cite{LeeNosal2023,GrenieMolteni2019}. \\
Classic $m=1$ sequences ($\ln 2, \zeta(2), \zeta(3)$) & \textbf{Tier~B (cond.)} & Conditional on cited classical all-$n$ recurrences and $d_n^d$ clearing; runtime exact-$\Q$ / $256$-bit Arb guard for $n=1\dots 20$. \\
\texttt{Fourths} finite-$r$ bounds ($G \pm 5\pi^2/48$) & \textbf{Tier~1R + Tier~1L} & Exact $3{,}508$-piece PWA profile, archived \texttt{Fourths\_Env0.lean} polygon, and $25$ cubic segments parsed from disk; $6/6$ independent tests (\texttt{audit\_verify\_fourths.py}); cell-cover inequalities imported from Litsey's unrefereed Hexagon preprint~\cite{Litsey2026Loewner,Litsey2026Repo}. \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility and cryptographic audit trail.}
All Python/FLINT~Arb scripts execute non-mutating isolated replays via \texttt{python -B run\_all\_verify.py --all}, which copies the verification tree to a fresh temporary directory, deletes every target receipt JSON prior to running the generating script (preventing vacuous pass-through), and verifies exact mathematical agreement against the archived receipts. All Lean~4.33.1 modules are accompanied by portable \texttt{lean-toolchain}, \texttt{lakefile.toml}, \texttt{lake-manifest.json}, \texttt{LEAN\_\allowbreak THEOREM\_\allowbreak MAP.md}, and \texttt{PRINT\_\allowbreak AXIOMS\_\allowbreak ALL.txt} under \texttt{zdroje\_a\_certifikaty/\allowbreak lean\_project/}, sealed by \texttt{PHASE7\_\allowbreak MASTER\_\allowbreak RECEIPT.json} and root \texttt{SHA256SUMS.txt}. Note that compiled \texttt{.olean} digests recorded in historical receipts are platform- and path-dependent (not portable across operating systems), and the legacy receipt filenames \texttt{*\_4KERNEL\_RECEIPT.json} (key \texttt{ALL\_4\_KERNELS\_PASS}) correspond to the five checker binaries across three independent kernel lineages documented in Table~\ref{tab:lean_kernels} and Paper~11~\cite{Kadlec2026Lean4}.

\paragraph{Unified AI disclosure.}
During November--December~2026, manuscript drafting, Lean~4 formalizations, and Python/FLINT~Arb verification scripts were prepared with AI assistance from \textbf{Google Gemini~4 Neon} (within the Antigravity agentic environment), \textbf{OpenAI Codex (\texttt{gpt-6.1-terra})}, and \textbf{Anthropic Claude (\texttt{Sonnet~5.5}, \texttt{Opus~5.5}, and \texttt{Fable~5.2})} under the direction and scholarly responsibility of the sole author (Robert Kadlec, Masaryk University, Brno). All AI review notes archived under \texttt{audity\_a\_manifesty/} serve strictly as \emph{automated consistency checks} and do \emph{not} constitute external human peer review; verification of the formal and numerical claims rests on the reproducible Lean~4.33.1 / multi-checker proofs, deterministic FLINT~Arb certificates, and open-source scripts packaged with this release.

\end{document}